\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal Sections of Nef Cones in Codimension Two},pdfauthor={Sayed Barez},
 pdfsubject={Nef cycle classes, convex sets and undecidability in algebraic geometry}}
\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\JJ}{\mathcal J}
\newcommand{\Nef}{\operatorname{Nef}}
\newcommand{\Eff}{\overline{\operatorname{Eff}}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\tr}{\mathsf t}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\allowdisplaybreaks[1]
\title{\LARGE Universal Sections of Nef Cones\\[3pt]in Codimension Two}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For each $r\ge1$ we construct a smooth projective variety over $\mathbb Q$ whose codimension-two nef cone realizes every effectively closed convex subset of $[-1,1]^r$ by parallel affine sections. The direction classes are fixed and the translation is quadratic in an integer index. An embedded elliptic square witnesses every failure of nefness in these sections. We use the Hodge index theorem and two exceptional divisors to force integral slopes on an arbitrary surface. A blowup of projective space gives the same universality in codimension three on a rational variety of Picard number two. We also construct a noncomputable nef threshold for two big effective cycles. On a fixed smooth rational variety of Picard number two, nefness is undecidable even for a single geometrically integral subvariety of codimension four with big numerical class.
\end{abstract}

\section{Introduction}

Let $X$ be a smooth projective variety. We use numerical equivalence and write $N^k(X)$ for
the real vector space of codimension-$k$ classes. The nef cone is
\[
 \Nef^k(X)=\{\gamma\in N^k(X):\gamma\cdot S\ge0
                   \text{ for every integral }k\text{-fold }S\subset X\}.
\]
Thus $\Nef^k(X)$ is dual to the entire closed cone $\Eff_k(X)$ of effective $k$-cycles. We
call a numerical class big if it is interior to the closed effective cone in its own
dimension. For varieties over $\Q$, we compute the numerical spaces and positivity after base
change to $\C$ unless otherwise specified.

We ask which compact convex sets one can obtain by intersecting such a cone with an affine
space given by algebraic cycles. There is a computability restriction over number fields. One
can list the algebraic test varieties and compute the corresponding intersection numbers. The
main result shows that this restriction suffices already in codimension two.

\subsection{Universal sections}

A closed set in $\R^r$ is \emph{effectively closed} if its complement is a computably
enumerable union of open boxes with rational endpoints. Write $\N=\{0,1,\ldots\}$. Fix an
effective enumeration of programs that print rational affine inequalities in $r$ variables.
Ignore malformed outputs. Let $K_n$ be the intersection of $[-1,1]^r$ with the closed
halfspaces printed by program $n$. Empty sets are allowed.

\begin{thm}\label{thm:universal}
For every $r\ge1$ there are a smooth projective variety $X_r/\Q$ and fixed integral cycle
classes $A,B,C,D_1,\ldots,D_r$ of codimension two over $\Q$ such that for all $n\in\N$,
\begin{equation}\label{eq:main}
 K_n=\left\{t\in\R^r:
        A+nB+n^2C+\sum_{i=1}^r t_iD_i\in\Nef^2(X_r)\right\}.
\end{equation}
The $D_i$ are linearly independent. The variety is a product of blowups at the origin of
powers of a single elliptic curve $E$. The classes are integral linear combinations of
products of divisors. For every $t\notin K_n$ there is a smooth surface over $\Q$ isomorphic
to $E^2$ on which the class in \eqref{eq:main} has negative degree.

The sets $K_n$ exhaust the effectively closed convex subsets of the cube. Conversely, any
affine inverse image of a nef cone given by explicit rational cycle combinations over
algebraic numbers on a smooth projective variety over a number field is effectively closed
and convex.
\end{thm}

It follows that after a rational rescaling the construction realizes every effectively closed
compact convex subset of $\R^r$. Boundedness is relevant here. If a nef cone contains a line,
its direction pairs to zero with every test cycle and is therefore numerically zero. Thus an
injective affine section contains no line.
Section~\ref{sec:threshold} treats a family of unbounded sections separately.

\subsection{Rational varieties and integral subvarieties}

\begin{thm}\label{thm:rational}
For each $r$ one can realize \eqref{eq:main} in $\Nef^3(Y_r)$ for a fixed smooth projective
$\Q$-rational variety $Y_r$ of Picard number two. All classes in the family with
$t\in[-1,1]^r$ can be taken big. For rational $t$ in the cube a positive integral multiple
has an effective representative over $\Q$.

There is also a fixed smooth projective $\Q$-rational variety $Y$ of Picard number two on which
every lower semicomputable $\alpha\in(0,1)$ occurs as
\[
          \inf\{t\in\R: U+tV\in\Nef^3(Y)\}
\]
for big effective integral cycles $U,V$ over $\Q$ with $V$ nef. In particular the threshold
of two fixed cycles can be a noncomputable real.
\end{thm}

\begin{thm}\label{thm:strict}
There is a fixed smooth projective $\Q$-rational variety $Z$ of Picard number two for which
nefness of the numerical class of a geometrically integral codimension-four subvariety given
by equations is undecidable. More precisely, for a fixed computably enumerable complete set
$\mathcal K\subseteq\Z_{>0}$ there is a computable sequence of such subvarieties $V_n\subset
Z$ with big classes satisfying
\begin{equation}\label{eq:decision}
             [V_n]\in\Nef^4(Z)\quad\Longleftrightarrow\quad n\notin\mathcal K .
\end{equation}
Their Chow classes are given by one polynomial of degree at most four in $n$ with
coefficients in $\CH^4(Z)$. Each $V_n$ is the strict transform of a smooth geometrically
integral complete intersection of four hypersurfaces of equal degree in a fixed projective
space. Every failure in \eqref{eq:decision} is detected by a smooth geometrically integral
fourfold defined over $\Q$.
\end{thm}

In Theorem~\ref{thm:strict} the input consists of one subvariety at a time. The strict
transform may be singular. All the ambient varieties above satisfy the rational Hodge
conjecture on all their powers, as explained in Section~\ref{sec:hodge}.

\subsection{Method and context}

Debarre, Ein, Lazarsfeld and Voisin \cite{delv} analyze positivity of higher-codimension
cycles on abelian varieties. Fulger and Lehmann \cite{fl} study several cones of positive
dual classes. The choice of the full dual of the effective cone in this paper requires a
bound valid on \emph{every} integral test surface, including surfaces contained in
exceptional divisors.

In Section~\ref{sec:gap}, on the product of two blown-up elliptic powers, a pair of integer
columns with the same
entries gives an embedded elliptic square. Products of divisors on this square evaluate as
squares of determinants, so one can impose integer multiplication. The geometric difficulty
is to exclude other surfaces from the numerical test. The gap in Proposition~\ref{prop:gap}
does this uniformly in the size of the entries. One application of the Hodge index theorem
gives a common real slope for the two rows, and the two exceptional divisors force its
nearest integer to give exact equations.

We use the Davis--Putnam--Robinson--Matiyasevich theorem \cite[Theorem~8.1]{davis} to pass
from enumerated tests to finitely many integer equations. The matrix inequality in
Section~\ref{sec:section} then combines all tests into a single affine class. Finally, the
self-intersection
formula for an exceptional divisor carries the construction to a rational variety.
Prescribing the generic lengths of a base scheme on the next blowup center makes the input
itself irreducible.

\section{A gap on all integral surfaces}\label{sec:gap}

Let $E$ be an elliptic curve with origin $0$, and take $L\ge2$. Put
\[
             B_L=\Bl_0(E^L),\qquad X=B_L\times B_L .
\]
Write $x_i,y_i$ for the elliptic coordinate maps, $0\le i<L$, pulled back to $X$ by the two
blowdowns. Write $D_x,D_y$ for the exceptional divisors pulled back from the respective
factors. For a morphism $u$ to $E$ let $H(u)$ denote the numerical divisor class of
$u^*\OO_E(0)$. It is nef and is numerically zero for a constant map. Put
\[
 X_i=H(x_i),\qquad Y_i=H(y_i),\qquad
 \pair uv=\tfrac12\bigl(H(u+v)-H(u)-H(v)\bigr).
\]
The sum of morphisms here uses the elliptic curve law.

\subsection{The numerical test}

For $k=(k_1,\ldots,k_{L-1})\in\Z^{L-1}$ let $\iota_k:E\to B_L$ be the lift of
\[
                    s\longmapsto (s,k_1s,\ldots,k_{L-1}s).
\]
The ideal of the origin pulls back to the ideal of $0$ on $E$, so the lift exists. It is a
section of the first coordinate map and hence a closed immersion. Call
$W_k=\iota_k(E)\times\iota_k(E)$ a \emph{column surface}. In particular both rows use the
same $k$.

Consider the classes
\begin{equation}\label{eq:delta}
\begin{aligned}
 d&=X_0Y_0,\qquad F=X_0+Y_0,\qquad m_x=D_xY_0,\qquad m_y=D_yX_0,\\
 T_i&=\pair{x_0}{x_i}+\pair{y_0}{y_i},\\
 P_i&=X_iY_0+X_0Y_i-T_i^2 \qquad (1\le i<L),\\
 \Delta&=2d-m_x-m_y+64\sum_{i=1}^{L-1}P_i .
\end{aligned}
\end{equation}
For a class $\gamma$ of codimension two write $\gamma(S)=\deg(\gamma\cdot[S])$.

\begin{prop}\label{prop:gap}
For every integral surface $S\subset X$ one has
\[
 \begin{cases}
   \Delta(S)=0,\quad d(S)=1, & S=W_k\text{ for some }k,\\
   \Delta(S)\ge \tfrac12 d(S), & \text{otherwise}.
 \end{cases}
\]
In particular $\Delta$ is nef. The statement holds over every algebraically closed field.
\end{prop}

\subsection{A common slope on the two rows}

We give an intersection-theoretic proof. On a projective variety the rule $u\mapsto H(u)$ is
quadratic. Indeed the theorem of the cube for the symmetric line bundle $\OO_E(0)$ gives the
biadditivity of the second difference by pullback from $E^3$ \cite[Tag 0BF4]{stacks}.
Symmetry gives $H(-u)=H(u)$ and $H(0)=0$, hence $\pair uu=H(u)$. For a finite list of maps we
use the resulting quadratic polynomial to define $H(\sum t_i u_i)$ for real coefficients. For
rational coefficients a common denominator reduces this class to a nonnegative multiple of
the pullback of a point. By continuity the real classes are nef, and their squares vanish
numerically, since that identity holds already at rational coefficients.

Fix $S$ and pass to a smooth projective resolution. Resolution of integral surfaces is
available in arbitrary characteristic \cite[Tag 0BGJ]{stacks}. The projection formula
computes all required intersections there. Until the end of the proof, products of two
divisors denote intersection numbers on this resolution, and $d,m_x,m_y,P_i$ denote their
values on $S$.

\begin{lem}\label{lem:slope}
Each $P_i$ is nonnegative. For $d>0$, set $t_i=FT_i/(2d)$. Then
\begin{equation}\label{eq:residual}
   H(x_i-t_ix_0)Y_0+H(y_i-t_iy_0)X_0\le P_i.
\end{equation}
For $d=0$ one has $P_i\ge X_iY_0+X_0Y_i$.
\end{lem}
\begin{proof}
Taking the linear coefficient of $H(x_0+t x_i)^2=0$ gives $X_0\pair{x_0}{x_i}=0$, and the
analogous identity holds in the other row. Thus for every real $t$,
\[
\begin{aligned}
 R_i(t)&=H(x_i-tx_0)Y_0+H(y_i-ty_0)X_0\\
       &=X_iY_0+X_0Y_i-2tFT_i+2t^2 d\ge0 .
\end{aligned}
\]
When $d>0$ the class $F$ has square $2d$, and $T_i-t_iF$ is perpendicular to $F$. The Hodge
index theorem \cite[V, Theorem~1.9]{hart} implies $T_i^2\le2d t_i^2$. Hence
\[
      0\le R_i(t_i)=X_iY_0+X_0Y_i-2d t_i^2\le P_i .
\]
This estimate uses a single minimizing scalar for both rows.

When $d=0$, nonnegativity of the affine polynomial $R_i(t)$ on the real line implies
$FT_i=0$. If $F$ is numerically nonzero its orthogonal complement is negative semidefinite,
by the same signature theorem and $F^2=0$. If $F=0$ numerically, then both $X_0$ and $Y_0$
are numerically zero by nefness. The maps $x_0,y_0$ are constant, since a nonconstant map to
a curve pulls a point back to a divisor of positive degree against an ample divisor.
Translation on $E$ preserves the numerical class of a point, so $T_i=0$ numerically in this
case. In both cases $T_i^2\le0$, proving the last assertion.
\end{proof}

\subsection{Rounding by means of the exceptional divisors}

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
For every integral linear combination $u$ of the first row whose restriction to $S$ is not
identically the origin, one has
\begin{equation}\label{eq:exceptional}
                             m_x\le H(u)Y_0 .
\end{equation}
Indeed the corresponding nonzero homomorphism $E^L\to E$ has a zero divisor containing the
origin. Its total transform minus the exceptional divisor is effective and does not contain
$S$. Intersect its restriction with the nef class $Y_0$. This argument includes a restriction
that is constant with nonzero value. If the whole row is identically the origin, $S\subset
D_x$ and $-D_x$ restricts there to the pullback of a hyperplane class from the exceptional
projective space, giving $m_x\le0$. Both statements hold with the two rows interchanged.

If $d=0$, bound each exceptional term using one coordinate that is not identically the
origin, if there is one. A leading coordinate gives the bound zero. Any other coordinate
gives a term of the form $X_iY_0$ or $X_0Y_i$. Lemma~\ref{lem:slope} gives
\[
                         m_x+m_y\le\sum_{i>0}P_i,
\]
even if the chosen indices coincide. This proves the assertion for $d=0$.

Suppose $d>0$. The leading coordinates are nonconstant, so $m_x,m_y\le d$. If
$\Delta(S)<d/2$, all summands of
\[
             \Delta(S)=(d-m_x)+(d-m_y)+64\sum_{i>0}P_i
\]
are nonnegative. Consequently $m_x,m_y>d/2$ and $P_i<d/128$ for every $i$. Choose an integer
$k_i$ nearest to $t_i$. The function $u\mapsto\sqrt{H(u)Y_0}$ is a seminorm on the real span
of the row maps, because its square is a positive semidefinite quadratic form. Using
\eqref{eq:residual} gives
\[
 \sqrt{H(x_i-k_i x_0)Y_0}
   \le \sqrt{P_i}+|k_i-t_i|\sqrt d
   <\left(\frac1{\sqrt{128}}+\frac12\right)\sqrt d
   <\sqrt{d/2}.
\]
By \eqref{eq:exceptional}, $x_i=k_ix_0$ identically on $S$. The second summand of
\eqref{eq:residual} gives $y_i=k_i y_0$ with the very same integer. The map to $(x_0,y_0)$ is
dominant because $d>0$. Thus the blowdown image is the prescribed product of columns, and its
dense open away from both centers determines $S=W_k$.

Conversely, on $W_k$ one has $d=m_x=m_y=1$, $T_i=k_iF$, $X_i=k_i^2X_0$ and $Y_i=k_i^2Y_0$.
Substitution into \eqref{eq:delta} gives $P_i=0$ and $\Delta(S)=0$.
\end{proof}

\section{Testing integer equations with surfaces}\label{sec:integer}

Fix a computably enumerable relation $\mathcal R\subseteq\N\times\Z^m$. We require a finite
system of equations whose integer solutions record all its outputs for a given input $n$. The
Davis--Putnam--Robinson--Matiyasevich theorem \cite[Theorem~8.1]{davis} gives such a system.
To use the formulation for positive integers, represent signed entries as differences of two
nonnegative integers, enumerate all such representations, and shift nonnegative parameters by
one. For existential variables, nonnegativity can be imposed by a sum of four integer squares.

Expand the resulting polynomials by introducing one variable for each intermediate sum or
product. Write the entire list of integer variables as $k_1,\ldots,k_{L-1}$, with $k_0=1$
reserved for constants. Use one variable $k_h$ for the program index and distinct variables
$k_{a_1},\ldots,k_{a_m}$ for the entries of the output $w$. The equations are now of the
three types in the following table. Each equation contributes the indicated codimension-two
class on $B_L\times B_L$.
\[
\begin{array}{c|c|c}
 \text{equation}&\text{class}&\text{degree on }W_k\\ \hline
 \sum_i c_i k_i=0 & H(\sum_i c_i x_i)Y_0 & (\sum_i c_i k_i)^2\\[2pt]
 k_i k_j=k_l & H(x_i+y_l)H(x_0+y_j) & (k_i k_j-k_l)^2\\[2pt]
 k_h=n & H(x_h-nx_0)Y_0 & (k_h-n)^2
\end{array}
\]
Each class is a product of nef divisors and hence nef on surfaces. On $E^2$ the degree of the
product of two point pullbacks is the square of the determinant of their two coefficient
rows. For nonzero determinant this follows from Smith normal form and $\deg[a]=a^2$,
including inseparable degrees. For determinant zero the image has dimension less than two.

Write $Q_n$ for the sum of the classes in the table, one term per equation, and put
$G_n=4(\Delta+Q_n)$. The quadratic identity for $H$ makes $G_n$ a polynomial of degree at
most two in $n$, with fixed rational cycle coefficients.

\begin{cor}\label{cor:test}
For every integral surface $S$,
\begin{equation}\label{eq:test}
 \begin{cases}
 G_n(S)=0,\ d(S)=1 &\text{if }S=W_k\text{ for a solution }k,\\
 G_n(S)\ge2d(S) &\text{otherwise}.
 \end{cases}
\end{equation}
In particular $G_n-d$ fails to be nef exactly when $\mathcal R(n,w)$ holds for some $w$.
\end{cor}
\begin{proof}
Off the column surfaces use Proposition~\ref{prop:gap}. On a column a failed equation
contributes a positive integer, and a solution contributes zero to every term.
\end{proof}

\section{From halfspaces to one nef class}\label{sec:section}

\subsection{Encoding a rational inequality with room for rounding}

Set $m=4(2+2r)$. Repeat each entry of
\[
                   1,-1,t_1,-t_1,\ldots,t_r,-t_r
\]
four times to obtain $h_1(t),\ldots,h_m(t)$. Write $H_t$ for their diagonal matrix. For
$w,u\in\R^m$ use $\|w\wedge u\|^2=\sum_{i<j}(w_i u_j-w_j u_i)^2$.

\begin{lem}\label{lem:margin}
There is a computably enumerable relation $\mathcal R(n,w)$ on $\N\times(\Z^m\setminus\{0\})$
with the following properties.
\begin{align}
 t\in K_n,\quad\mathcal R(n,w)&\ \Longrightarrow\
     u^\tr H_tu+\|w\wedge u\|^2\ge0\quad\text{for all }u\in\R^m,
                                                     \label{eq:matrix}\\
 t\notin K_n &\ \Longrightarrow\
     w^\tr H_tw<0\quad\text{for some }w\text{ with }\mathcal R(n,w).
                                                     \label{eq:failure}
\end{align}
\end{lem}
\begin{proof}
Include the cube inequalities among those printed. For every listed inequality $\ell(t)\ge0$
and every integer $a\ge1$ take the shifted form $\ell(t)+1/a$. Choose a rational $M\ge1$ at
least the sum of the absolute values of its coefficients. The affine form $(\ell(t)+1/a)/M$
is a convex combination of the displayed functions before repetition. Use the absolute values
of the coefficients divided by $M$ as weights on the appropriate signs, and divide the unused
weight equally between $1$ and $-1$.

Every nonnegative rational is a sum of four rational squares by Lagrange's theorem after
clearing a square denominator. Find such squares by finite search. They give a rational unit
vector $e$ satisfying the polynomial identity
\[
                      e^\tr H_t e=(\ell(t)+1/a)/M .
\]
Set $\delta=1/(aM)$. Enumerate a positive integral multiple $w$ of $e$ with integral entries
and $\|w\|^2\ge1+1/\delta$. Interleave these computations for all printed inequalities and
all $a$.

If $t\in K_n$, then $\|H_t\|_{\rm op}\le1$ and $e^\tr H_t e\ge\delta$. Write $u=\mu e+v$ with
$e\perp v$. We have
\[
 u^\tr H_tu+\|w\wedge u\|^2
 \ge\delta\mu^2-2|\mu|\|v\|+(\|w\|^2-1)\|v\|^2
 \ge0.
\]
If $t\notin K_n$, some printed inequality is strictly violated. For sufficiently large $a$
its shift still has negative value, proving \eqref{eq:failure}. This direction includes
points outside the cube.
\end{proof}

\subsection{One common row}

Apply Section~\ref{sec:integer} to the single relation of Lemma~\ref{lem:margin}, fixing $L$
and all output indices $a_i$. On
\[
                 X_r=(B_L)_x\times\prod_{j=1}^m(B_L)_{y^{(j)}}
\]
write $x_s,y_s^{(j)}$ for the row coordinates, $z_j=y^{(j)}_0$ and $Z_j=H(z_j)$. Pull back
$G_n$ and $d$ from the pair of factors $(x,y^{(j)})$ to obtain $G_{n,j}$ and $d_j=H(x_0)Z_j$.
Define
\begin{equation}\label{eq:gamma}
 \begin{aligned}
 P_{ij}'&=\frac12\sum_{\sigma=\pm1}
        H(x_{a_i}+\sigma z_i)H(x_{a_j}+\sigma z_j),\\
 \Gamma(n,t)&=\sum_{j=1}^m\bigl(G_{n,j}+h_j(t)d_j\bigr)+\sum_{i<j}P_{ij}' .
 \end{aligned}
\end{equation}
The mixed terms $P_{ij}'$ are nef. The $G_{n,j}$ are nef by \eqref{eq:test} and the
projection formula. The same first row is used in all $m$ pairs.

\begin{prop}\label{prop:section}
The class $\Gamma(n,t)$ is nef if and only if $t\in K_n$. Every failure is detected by the
image of a closed immersion of $E^2$ defined over the field of definition of $E$.
\end{prop}
\begin{proof}
Suppose first that $t\in K_n$. Let $S$ be any integral surface in $X_r$. Its proper
pushforward under a pair projection is either zero or a positive integral multiple of an
integral surface. If
\begin{equation}\label{eq:large}
                            G_{n,j}(S)\ge2d_j(S)
\end{equation}
for every $j$, then $|h_j(t)|\le1$ gives $\Gamma(n,t)(S)\ge0$.

Otherwise one projection has image $W_k$ for an integer solution $k$, by
Corollary~\ref{cor:test}. On $S$ itself we then have
\[
             x_s=k_s x_0\quad(1\le s<L),\qquad
             w_i=k_{a_i},\qquad\mathcal R(n,w).
\]
This one projection supplies the same $w$ for all mixed terms even if the other projections
have different images.

Work on a smooth resolution of $S$ and abbreviate $x=x_0$. The coefficient of $ab$ in the
identity $H(x+a z_i+b z_j)^2=0$ gives
\[
                     2\pair{x}{z_i}\pair{x}{z_j}
                       =-H(x)\pair{z_i}{z_j}.
\]
Expanding the sign average in \eqref{eq:gamma} now yields
\begin{equation}\label{eq:cross}
 \begin{aligned}
 P_{ij}'(S)
   &= H(x)\bigl(w_i^2 Z_j+w_j^2 Z_i-2w_iw_j\pair{z_i}{z_j}\bigr)
         +Z_i Z_j\\
   &= H(x)H(w_i z_j-w_j z_i)+Z_i Z_j.
 \end{aligned}
\end{equation}
Here all divisor products on the right are numbers. The matrix
$M_{ij}=H(x)\pair{z_i}{z_j}$ is positive semidefinite, since
$\lambda^\tr M\lambda=H(x)H(\sum_i\lambda_i z_i)\ge0$ for real $\lambda$. Factor
$M=\sum_{\nu}u_\nu u_\nu^\tr$. Then \eqref{eq:cross} gives
\[
 \sum_j h_j(t)d_j(S)+\sum_{i<j}P_{ij}'(S)
   =\sum_\nu\bigl(u_\nu^\tr H_tu_\nu+\|w\wedge u_\nu\|^2\bigr)
                  +\sum_{i<j}Z_i Z_j\ge0
\]
by \eqref{eq:matrix}. All $G_{n,j}(S)$ are nonnegative. This proves nefness on every integral surface.

Conversely, take $t\notin K_n$ and choose $w$ as in \eqref{eq:failure} with an integer
solution $k$ extending it. Put $w'=w/\gcd_i|w_i|$. Define a morphism $E^2\to X_r$ by
\[
          (s,u)\longmapsto
          \bigl(\iota_k(s),\,\iota_k(w'_1u),\ldots,\iota_k(w'_mu)\bigr).
\]
For zero entries this uses the fixed point $\iota_k(0)$ in the exceptional divisor.
Primitivity gives integers $b_j$ with $\sum b_jw'_j=1$. The morphism $(x_0,\sum_j b_j z_j)$
is a left inverse, proving that the displayed map is a closed immersion.

Each nonconstant second row gives a pair image $W_k$ solving the system. The other pair
projections have dimension one, so all the $G_{n,j}$ have degree zero on the image. Also $Z_i
Z_j=0$ there and $w_i z_j-w_j z_i$ is identically zero. Thus \eqref{eq:cross} vanishes and
the remaining degree is
\[
                           (w')^\tr H_t w'<0 .
\]
The original $w$ is retained in the first row, and only the second rows use the primitive vector $w'$.
\end{proof}

\begin{proof}[Geometric part of Theorem~\ref{thm:universal}]
Take any elliptic curve $E/\Q$. The coefficient of $n$ and that of $n^2$ in \eqref{eq:gamma} come from
\[
               H(x_h-nx_0)=X_h-2n\pair{x_h}{x_0}+n^2X_0 .
\]
All coefficients in \eqref{eq:gamma} are rational combinations of products of divisors over
$\Q$, so multiply by one positive integer to obtain integral coefficients. The $d_j$ are
independent by testing on the products of the leading coordinate curves in the first factor
and the $j$th factor, keeping the others constant. Since the coefficients of the $t_i$ use
disjoint nonempty groups of $d_j$, the direction classes are independent.
Proposition~\ref{prop:section} proves \eqref{eq:main}.
\end{proof}

\begin{rem}
The argument uses only intersection theory on surfaces, the theorem of the cube and degrees
of integer multiplication maps. In particular the construction of
Proposition~\ref{prop:section} works over every algebraically closed field. In characteristic
two the negative sign means the inverse map of the elliptic curve, and the average in
\eqref{eq:gamma} is taken in a rational numerical space.
\end{rem}

\section{Effective closedness in both directions}\label{sec:converse}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:universal}]
Let $K\subseteq[-1,1]^r$ be effectively closed and convex. Enumerate all rational affine
forms $\ell$ strictly positive on $K$. For each candidate, search for a finite cover of the
compact rational polytope
\[
                       \{t:\ell(t)\le0\}\cap[-1,1]^r
\]
by boxes in the enumerated complement. A proposed finite cover is checkable by rational
linear feasibility, after taking the finite alternatives for the complement of each box.
Compactness guarantees success exactly for the desired forms. Interleave the searches. Strict
separation of each point outside a nonempty $K$ and rational perturbation on a compact set
give a listed inequality excluding that point. For $K=\varnothing$ the test accepts even the
form $-1$. Conversely the open violations of any enumerated list of rational halfspaces are
effectively open.

For the geometric converse take a smooth projective variety over a number field and an affine
map to $N^k$ whose coefficients are specified rational combinations of cycles over
$\overline{\Q}$. Enumerate homogeneous ideals over number fields, retaining integral
$k$-dimensional subvarieties after base change to $\overline{\Q}$. The necessary dimension
and geometric primality tests can be performed by elimination and primary decomposition.
Intersection numbers with the given cycles are computable by Poonen, Testa and van Luijk
\cite[Lemma~8.7]{ptv}. Each test gives a rational affine inequality.

It suffices to use this list even for nefness over $\C$. A complex integral test variety
determines a point of a Hilbert scheme over $\overline{\Q}$. Choose an irreducible component
containing the point after scalar extension. Components over the algebraically closed field
$\overline{\Q}$ remain geometrically irreducible. In the flat universal family the
geometrically integral locus is open near the given point, and that nonempty open contains a
point over $\overline{\Q}$. The cycles in the two fibers are algebraically equivalent over
$\C$, so their intersection numbers with every fixed coefficient agree. A negative test
therefore occurs already on the list. Enumerating rational boxes with closures in the open
halfspaces of strict violation gives the required complement.
\end{proof}

\section{Passage to a rational variety}\label{sec:blowup}

Let $X$ be smooth, geometrically integral and projective of dimension $d$ with very ample
divisor $h$. Embed $X$ in $\PP^N$ by $h$, enlarging $N$ by a linear inclusion if necessary so
that $c=N-d\ge2$. Write
\[
       Y=\Bl_X\PP^N,\qquad j:D\hookrightarrow Y,\qquad p:D\to X .
\]
Let $H$ denote the hyperplane pullback to $Y$ and $\xi=-j^*D$ the relative hyperplane class
on $D$. Choose an integer $b$ sufficiently large that $B=bH-D$ is very ample and set
$\zeta=j^*B=\xi+b p^*h$. Such $b$ exists by relative very ampleness of $-D$. The variety $Y$
is smooth and rational. The blowup formula gives Picard number two, with generators $H,D$.

\subsection{A degree estimate}

For any integral $k$-dimensional subvariety $V$ of $X$, a general linear projection defines a
finite flat morphism $\pi:X\to\PP^d$ with $\pi^*\OO(1)=\OO_X(h)$. Indeed a general center of
the required dimension misses $X$ and the pullback of the hyperplane is ample, excluding
positive-dimensional fibers. Flatness follows from the Cohen--Macaulay property of the source
and regularity of the target. Then
\[
         \pi^*\pi_*[V]-[V]\ \text{ is effective},\qquad
         \pi^*\pi_*[V]=\deg_h(V)\,h^{d-k}\ \text{ in }\CH^{d-k}(X).
\]
The inverse image of $\pi(V)$ contains $V$ as a component with positive multiplicity. In
particular, for every nef class $\gamma$ of codimension $k$ and effective $k$-cycle $V$,
\begin{equation}\label{eq:degree}
 0\le \gamma\cdot V\le \deg_h(V)\deg_h(\gamma),
 \qquad \deg_h(\gamma)=\gamma\cdot h^{d-k}.
\end{equation}

\begin{prop}\label{prop:retraction}
Let $1\le k\le d$. For $\gamma\in N^k(X)$ and $a\in\R$ put
\[
      T_a(\gamma)=aH^{k+1}-j_*p^*\gamma,\qquad
      I(W)=j_*(\zeta^{c-2}p^*W)
\]
for a $k$-cycle $W$ on $X$. Then
\begin{equation}\label{eq:recover}
                    T_a(\gamma)\cdot I(W)=\gamma\cdot W
\end{equation}
for every $a$. If $a\ge b\deg_h(\gamma)$, then
\[
             T_a(\gamma)\in\Nef^{k+1}(Y)
                    \quad\Longleftrightarrow\quad
             \gamma\in\Nef^k(X).
\]
If $W$ is smooth and geometrically integral, $I(W)$ has a smooth geometrically integral
representative over the same infinite ground field.
\end{prop}
\begin{proof}
By the projective bundle formula \cite[\S3.3]{fulton} $p_*\zeta^{c-2}=0$ and
$p_*(\xi\zeta^{c-2})=1$. Since $j^*j_*$ is multiplication by $-\xi$ by the self-intersection
formula \cite[\S6.3]{fulton}, the projection formula gives \eqref{eq:recover}. The class
$I(W)$ for effective $W$ is effective, using general very ample sections. If $W$ is smooth
and geometrically integral, the projective bundle $p^{-1}(W)$ is so as well. Taking $c-2$
successive general hyperplane sections leaves dimension $k+1$ and preserves smoothness and
geometric integrality by the smoothness and irreducibility forms of Bertini's theorem
\cite[II, Theorem~8.18]{hart}, \cite[Tag 0G4C]{stacks}. Over an infinite field the open
conditions admit rational choices. This proves one direction.

Conversely assume $\gamma$ nef and let $S\subseteq Y$ be an integral $(k+1)$-fold. If $S$ is
not contained in $D$, the $k$-cycle $V=p_*j^*[S]$ is effective, possibly zero. Its degree
satisfies
\[
             \deg_h(V)=H^kD\cdot S
                       =b H^{k+1}\cdot S-H^k B\cdot S
                       \le b H^{k+1}\cdot S .
\]
Apply \eqref{eq:degree} to obtain $T_a(\gamma)\cdot S\ge0$. If instead $[S]=j_*[S']$ for
$S'\subseteq D$, then
\[
 T_a(\gamma)\cdot S
    =a h^{k+1}\cdot p_*[S']
       +\gamma\cdot p_*(\zeta [S'])
       -b\gamma\cdot (h\,p_*[S']).
\]
The middle term is nonnegative. Apply \eqref{eq:degree} to the effective class $h\,p_*[S']$
to bound the last term by the first in absolute value.
\end{proof}

\subsection{Big classes with effective representatives}

\begin{lem}\label{lem:big}
For $1\le s\le N$, the class $H^s$ is big. For any signed integral cycle $C$ of codimension
$s$ on $Y$, the Chow class $aH^s+C$ is represented by an effective integral cycle for all
sufficiently large integers $a$. Over $\Q$ the construction works over $\Q$.
\end{lem}
\begin{proof}
Apply the finite projection argument on $Y$ with the very ample divisor $B$. For an effective
integral cycle $W$ of codimension $s$ this makes $\deg_B(W)B^s-W$ effective in Chow. Thus for
a signed basis of $N^s(Y)$, a sufficiently large fixed multiple of $B^s$ plus or minus each
basis vector is effective. Their convex hull contains a neighborhood of that multiple,
proving bigness. Moreover
\[
             b^sH^s-B^s=D\sum_{i=0}^{s-1}(bH)^i B^{s-1-i}
\]
is effective since both divisor systems on the right are base point free. This proves bigness
of $H^s$. Applying the same argument to the negative part of $C$ proves the remaining
assertions. For rational data the projections and general sections can be chosen over $\Q$.
\end{proof}

\begin{proof}[Proof of the section assertion in Theorem~\ref{thm:rational}]
Apply Proposition~\ref{prop:retraction} with $X=X_r$ and $k=2$ to the integral polynomial
class $\gamma(n,t)$ of \eqref{eq:main}. Use
\[
                   a=M(1+n+n^2)
\]
with a fixed sufficiently large positive integer $M$. This dominates $b\deg_h(\gamma(n,t))$
uniformly on the cube. By Lemma~\ref{lem:big} we can also arrange that the transferred
classes are big and, for rational $t$, effective after clearing denominators. Explicitly,
take $M$ large enough for the constant part at every vertex of the cube and for the
coefficients of $n,n^2$ separately. For the constant part, convex combinations of these
finitely many classes give all $t$ in the cube, with rational weights for rational $t$.

For points outside the cube, the negative test lifts by \eqref{eq:recover} independently of
$a$. Thus the equality of sections holds on all of $\R^r$. Equation \eqref{eq:recover} also
preserves independence of the direction classes.
\end{proof}

\begin{cor}\label{cor:three}
There exist a fixed smooth projective $\Q$-rational variety $Y$ of Picard number two and
fixed big effective integral cycles $A_0,A_1,A_2$ of codimension three on $Y$ over $\Q$ such that
\begin{equation}\label{eq:polynomial}
              A(n)=A_0+nA_1+n^2A_2
      \quad\text{is nef if and only if}\quad n\notin\mathcal K
\end{equation}
for $n\ge1$. Every failure has a smooth geometrically integral threefold witness over $\Q$.
\end{cor}
\begin{proof}
Choose $\mathcal R$ in Corollary~\ref{cor:test} with some output precisely for $n\in\mathcal
K$. Clear denominators in $G_n-d$ by a fixed positive factor. Apply the transformation of
Proposition~\ref{prop:retraction} separately to its three polynomial coefficients. Choose the
respective hyperplane coefficients using Lemma~\ref{lem:big}, also requiring each to dominate
$b$ times the degree of its input. The combined hyperplane coefficient then satisfies the
proposition for every $n\ge1$. The negative column surfaces lift as asserted.
\end{proof}

\section{Noncomputable thresholds and quadratic paths}\label{sec:threshold}

A real number is lower semicomputable if it is the supremum of a computable increasing
sequence of rationals. We give a ray construction to ensure that the direction itself is nef.

\begin{proof}[Proof of the threshold assertion in Theorem~\ref{thm:rational}]
Modify Lemma~\ref{lem:margin} in one parameter by taking $m=8$ and $H_t=t\,\mathrm{Id}-P$,
where $P$ is the diagonal projection onto the last four coordinates. For a program
approximating $0<\alpha<1$ from below, enumerate all rational pairs $0\le s<s'<\alpha$ by
waiting for a lower approximation greater than $s'$. By four squares in each group there is a
rational unit vector $e$ with $e^\tr P e=s$. Use a positive integral multiple $w$ of $e$
satisfying
\[
                         \|w\|^2\ge1+\frac1{s'-s}.
\]
At $t=\alpha$, the matrix $H_t$ has operator norm at most one and $e^\tr H_t e\ge s'-s$. Thus
\eqref{eq:matrix} holds there by the same estimate, and for larger $t$ by monotonicity. Also
$h_j(t)\ge-1$ for all $t\ge\alpha$, the only bound needed when \eqref{eq:large} holds for
every $j$. If $t<\alpha$, choose $s>t$ in an enumerated pair. Then $w^\tr H_tw<0$.

The single relation on program indices and vectors used here gives one variety by
Proposition~\ref{prop:section}. The coefficient of $t$ is $\sum_j d_j$, a nef class. Apply
Proposition~\ref{prop:retraction} to the two coefficients after clearing denominators. Choose
the hyperplane additions large enough to make both big and effective by Lemma~\ref{lem:big}
and to satisfy the degree bounds separately. Then the transferred direction is nef, and the
bound for the combined class holds for $t\ge\alpha>0$. The negative witnesses for $t<\alpha$
survive by \eqref{eq:recover}. This proves that the full parameter set is $[\alpha,\infty)$.

For an explicit choice let $\mathcal H$ be the halting set numbered from zero and take
\[
                        \alpha=\frac14+\sum_{j\in\mathcal H}4^{-j-2}.
\]
This number lies in $(0,1)$ and is lower semicomputable. After subtraction of the constant
and all earlier contributions, the remaining terms after the $j$th have total at most one
third of $4^{-j-2}$. Approximation with error less than one twelfth of this weight decides
the $j$th bit by comparison with half the weight. Computability of $\alpha$ would therefore
decide $\mathcal H$.
\end{proof}

\begin{cor}\label{cor:path}
There is a fixed smooth projective variety over $\Q$ with a quadratic path of codimension-two
classes for each effectively closed $S\subseteq[0,1]$, such that the path is nef exactly for
parameters in $S$. The same holds in codimension three on a fixed smooth rational variety of
Picard number two.
\end{cor}
\begin{proof}
Enumerate rational open intervals $(a,b)$ covering the complement of $S$ in $[0,1]$ and
disjoint from $S$. In the square $[-1,1]^2$ impose $0\le s\le1$ and the halfspaces
\[
                       u-(a+b)s+ab\ge0 .
\]
On $u=s^2$ these inequalities are exactly $(s-a)(s-b)\ge0$. Apply
Theorems~\ref{thm:universal} and~\ref{thm:rational}. Only the constant term of the path
varies with the program index.
\end{proof}

For instance, one can arrange that the parameter set in Corollary~\ref{cor:path} has measure
at least $3/4$ and has no computable point. Run program $j$ on the precision request $j+5$
for every $j\ge0$, interleaving the runs. For each rational output remove the open interval
of radius $2^{-j-4}$ about that output. The total length removed is at most $1/4$. Each
computable real has a program returning approximations with error at most $2^{-p}$ for every
request $p$, so it is excluded at that program's own index.

\section{One geometrically integral input}

We turn the three effective cycles of Corollary~\ref{cor:three} into a single irreducible
input. The construction prescribes multiplicities along the blowup center while keeping the
degrees of the defining hypersurfaces linear in $n$.

\subsection{An ideal of the prescribed generic colength}

Let $Y$ and $A(n)$ be as in \eqref{eq:polynomial}, with $d=\dim Y$. Use a fixed embedding by
a very ample divisor $h$ into $\PP^N$ with $c=N-d\ge d+4$. We may increase $N$ by a linear
inclusion. Combine repeated components to write
\[
        A(n)=\sum_\lambda m_\lambda(n)[B_\lambda],\qquad
        m_\lambda(n)=a_\lambda+b_\lambda n+c_\lambda n^2 .
\]
The $B_\lambda$ are distinct integral subvarieties over $\Q$ of codimension three in $Y$. The
coefficients are nonnegative integers and each polynomial is nonzero. Put $B_{\rm
red}=\bigcup_\lambda B_\lambda$.

\begin{lem}\label{lem:length}
There is an effectively specified ideal sheaf $\JJ_n$ on $\PP^N$ containing $\II_Y$, with
zero set $B_{\rm red}$, such that at the generic point of $B_\lambda$ the image of $\JJ_n$ in
$\OO_Y$ is a parameter ideal of colength $m_\lambda(n)$. The sheaf $\JJ_n(C(n+1))$ is
globally generated for an integer $C$ independent of $n$.
\end{lem}
\begin{proof}
Work first at one component. In its three-dimensional regular local ring on $Y$ choose
regular parameters $u,v,w$ obtained by restricting homogeneous forms in its ideal. Indeed
homogeneous generators span the cotangent space there, so three suffice by Nakayama's lemma.
Equalize their degrees by powers of a linear form nonzero at the generic point. Use this form
also to homogenize the following local formulas.

Omit the index $\lambda$. If $c_\lambda=0$ or $n=1$, use the ideal $(w,u,v^{m_\lambda(n)})$.
In the other cases put
\[
       P=n,\qquad S=c_\lambda n-1,\qquad R=(b_\lambda+1)n+a_\lambda
\]
and use
\begin{equation}\label{eq:ideal}
                       (w,\ u^Pv,\ u^R+v^S).
\end{equation}
We have $S\ge1$ and $R\ge P$. In the regular local ring modulo $w$, intersection with the
divisor of $u^Pv$ is the sum of $P$ times the intersection with $u=0$ and once the
intersection with $v=0$. The colength is therefore
\[
                   PS+R=a_\lambda+b_\lambda n+c_\lambda n^2.
\]
Equivalently, modulo $w,u^R+v^S$ the parameters $u$ and $v$ are nonzerodivisors, so lengths
for their products add. Multiplying the last relation of \eqref{eq:ideal} by $v$ and $u^P$
gives $v^{S+1}=u^{R+P}=0$ in the quotient. The local ideal thus contains a power of the
maximal ideal of exponent at most a constant times $n+1$.

To the chosen homogeneous forms for this component add generators of
$\II_{B_\lambda}^{C_\lambda(n+1)}$ for a sufficiently large fixed $C_\lambda$. The generic
ideal on $Y$ is unchanged and the support of the quotient is now exactly $B_\lambda$. Take
the product of these ideals over all components and add $\II_Y$. The other component ideals
become units at the generic point in question. All the generators so obtained have degrees
bounded by $C(n+1)$ for some fixed $C$. This proves global generation after the indicated
twist. The generic lengths hold on every geometric component as well, by separability in
characteristic zero.
\end{proof}

\subsection{Four hypersurfaces in the ambient space}

Choose $q=M(n+1)$ with $M$ a sufficiently large fixed integer. Select four general degree-$q$
forms in $\JJ_n$ and let $W_n\subset\PP^N$ be their common zero scheme.

\begin{lem}\label{lem:ci}
The forms can be chosen over $\Q$ so that $W_n$ is a smooth geometrically integral complete
intersection of codimension four. The components of dimension $d-3$ of $W_n\cap Y$ are
precisely the prescribed components of $B_{\rm red}$, with the restrictions of the four forms
generating the ideals of Lemma~\ref{lem:length} at their generic points. There is no
component of larger dimension.
\end{lem}
\begin{proof}
Work first over $\overline{\Q}$. Let $\mathcal L=H^0(\PP^N,\JJ_n(q))$. Away from $B_{\rm
red}$ the linear system separates first jets. At a given point choose a generating form of
degree strictly less than $q$ which is nonzero there and multiply by forms of the remaining
positive degree. Their first jets span. At a fixed point outside $B_{\rm red}$ vanishing of
four forms imposes four independent conditions, and failure of independence of their
differentials imposes another $N-3$. Thus the bad incidence has codimension $N+1$ in the
parameter space for that point. Allowing the point to vary still leaves a proper subset.

Along $Y$, the subsystem $H^0(\PP^N,\II_Y(q))$ spans every conormal fiber, since $\II_Y(q)$
is globally generated for all large $q$. At a fixed point of $B_{\rm red}$ choose a
projection of the ambient cotangent space onto the conormal space which is the identity
there. The four projected differentials can take arbitrary values in this $c$-dimensional
space. Dependence has codimension $c-3>d$. Taking splittings on finitely many open charts and
using the incidence dimension bound shows that for general forms the projected differentials
are independent everywhere on the base locus. In particular the full differentials are
independent there. This proves smoothness and the expected codimension. The complete
intersection has positive dimension and is geometrically connected, for example by the Koszul
resolution and the cohomology of line bundles on $\PP^N$. Smoothness and connectedness give
geometric integrality.

On $Y\setminus B_{\rm red}$ the four vanishing conditions give, by incidence, an intersection
of dimension at most $d-4$ for a general tuple. At each of the finitely many generic points
of the prescribed components the images of $\mathcal L$ generate the chosen local ideal. Four
general elements span its three-dimensional quotient by the maximal ideal times that ideal.
Nakayama's lemma proves generation. All conditions hold on a common nonempty open in the
parameter space, and rational tuples are Zariski dense.
\end{proof}

\subsection{The cycle of the strict transform}

Write $Z=\Bl_Y\PP^N$ and reuse $H,j,D,p$ from Section~\ref{sec:blowup} for this blowup. Let
$V_n$ be the strict transform of $W_n$. Since $W_n$ is geometrically integral and meets the
complement of $Y$, so is $V_n$.

\begin{prop}\label{prop:chow}
In the integral Chow group $\CH^4(Z)$ we have
\begin{equation}\label{eq:chow}
               [V_n]=M^4(n+1)^4 H^4-j_*p^*[A(n)] .
\end{equation}
\end{prop}
\begin{proof}
Use the four original equations as sections of $qH$ on $Z$. Off $D$ their common zeros give
the dense open of $V_n$, with multiplicity one. On $D$ their common zero set is
$p^{-1}(W_n\cap Y)$. By Lemma~\ref{lem:ci} its largest components are $p^{-1}(B_\lambda)$ of
dimension
\[
                       d-3+c-1=N-4 .
\]
The divisors therefore meet properly. In the regular ambient space the intersection cycle is
the fundamental cycle of the common zero scheme, with the lengths at the generic points as
multiplicities \cite[\S\S2.3, 7.1]{fulton}.

Fix the generic point of $B_\lambda$. By invertible row operations take three of the
equations whose restrictions generate the ideal of Lemma~\ref{lem:length}. Subtract a
combination of them from the fourth, lifting the coefficients from the local ring of $Y$ to
the ambient local ring. The fourth equation now belongs to $\II_Y$ locally. Its first normal
part is nonzero at this generic point, since the independent projected differentials of
Lemma~\ref{lem:ci} stay independent under the row operations. Terms from differentiating the
coefficients vanish there.

The pullback of this fourth equation is a local equation of $D$ times a unit at the generic
point of $p^{-1}(B_\lambda)$. Indeed, after removal of one exceptional factor its restriction
to the projective normal fiber is the nonzero linear form given by that first normal part.
Modulo the exceptional equation the remaining three restrictions are the flat pullbacks of
the prescribed generators. Their local colength is still $m_\lambda(n)$, as is seen by
pulling back a composition series and localizing at the generic point of the projective
fiber. The residue field there simply extends the original residue field. Hence
\[
                   q^4H^4=[V_n]+\sum_\lambda
                                 m_\lambda(n)j_*p^*[B_\lambda],
\]
as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
The degree $\deg_h A(n)$ is a polynomial of degree at most two. Increase $M$ so that
$M^4(n+1)^4\ge b\deg_h A(n)$ for every $n\ge1$, with $b$ chosen on this second blowup.
The identity \eqref{eq:chow} of Proposition~\ref{prop:chow}, together with
Proposition~\ref{prop:retraction}, gives
\[
                  [V_n]\ \text{nef}\quad\Longleftrightarrow\quad
                  A(n)\ \text{nef}\quad\Longleftrightarrow\quad
                  n\notin\mathcal K.
\]
The smooth threefold witnesses of Corollary~\ref{cor:three} lift to smooth geometrically
integral fourfolds over $\Q$. To see bigness, choose fixed positive integers $a_i$ for which
$a_i H^4-j_*p^*A_i$ are big by Lemma~\ref{lem:big}. Increase $M$ to dominate
$a_0+na_1+n^2a_2$ by $M^4(n+1)^4$. Formula~\eqref{eq:chow} then writes $[V_n]$ as a sum of
big classes and a nonnegative multiple of $H^4$.

The centers, embeddings, generators and sufficiently large constants are fixed finite data.
Given $n$, form the ideals in Lemma~\ref{lem:length} and enumerate rational tuples of forms
in their degree-$q$ system. Smoothness, dimension and the independence of the projected
differentials on the chosen charts are decidable by elimination and the Jacobian criterion.
The bound on the dimension off the base locus is checked by saturation. At each prescribed
generic point the generation test is a rank calculation over its function field. The
existence proof in Lemma~\ref{lem:ci} guarantees termination. Compute the strict transform by
saturation with the exceptional ideal, then express it in a fixed projective embedding of $Z$
by elimination.

A decision procedure for nefness on these individual subvarieties would decide the complement
of $\mathcal K$. This is impossible. The non-nef cases can also be enumerated by the
intersection tests of Section~\ref{sec:converse}.
\end{proof}

\section{Hodge classes on the ambient varieties}\label{sec:hodge}

The ambient varieties in Theorems~\ref{thm:universal}--\ref{thm:strict} may all be built from
powers of one elliptic curve, points and projective spaces by products and smooth blowups. We
record the resulting property of their complex fibers.

\begin{prop}
Every rational Hodge class on every self-product of each of these ambient varieties is algebraic.
\end{prop}
\begin{proof}
The Hodge conjecture holds for all powers of one elliptic curve
\cite[Proposition~5]{schnell}. For a smooth center $Y\subset X$ of codimension $c$, the
cohomological blowup formula \cite[Theorem~7.31]{voisin} is
\[
 H^j(\Bl_Y X,\Q)\simeq
 H^j(X,\Q)\oplus\bigoplus_{i=1}^{c-1}H^{j-2i}(Y,\Q)(-i).
\]
The maps into the cohomology of the blowup are pullback and the compositions of pullback to
the exceptional divisor, multiplication by a power of its relative hyperplane class, and
Gysin pushforward. They are induced by algebraic correspondences. Apply the formula to each
factor of a product, using the K\"unneth isomorphism and the projective bundle formula. The
resulting summands are Tate twists of cohomology groups of powers of $E$, and every Hodge
class maps back from algebraic classes on those powers.
\end{proof}

\end{document}